\documentclass[11pt, a4paper]{article}

\usepackage[a4paper, margin=2.5cm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[utf8]{inputenc}
  \usepackage[T1]{fontenc}
  \usepackage[english]{babel}
\else
  \usepackage{fontspec}
  \usepackage[english, bidi=basic, provide=*]{babel}
  \babelprovide[import, onchar=ids fonts]{english}
  \babelfont{rm}{Noto Sans}
\fi

\usepackage{amsmath, amssymb, amsthm}
\usepackage{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}

\theoremstyle{definition}
\newtheorem{definition}{Definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\fin}{\mathrm{fin}}
\newcommand{\ad}{\operatorname{ad}}

\title{\textbf{Resonant CCR algebras and a universal short-time correction to frequency conversion}}
\author{Ivan Pavlov\thanks{ORCID: \href{https://orcid.org/0009-0007-8035-9871}{0009-0007-8035-9871}}}
\date{}

\begin{document}

\maketitle

\begin{abstract}
We formulate lossless, resonant multiphoton frequency conversion of arbitrary stoichiometry $\mathbf{r}=(r_1,\ldots,r_d)\in\Z_{>0}^d$ inside the polynomial canonical commutation relation (CCR) $*$-algebra. Using the $\Z^d$-grading induced by the quantum Manley--Rowe conserved charges, the interaction Hamiltonian has grade zero and decomposes in the vacuum GNS Fock representation into finite-dimensional charge sectors, making essential self-adjointness elementary. Berezin--Wick symbols recover the classical coupled-mode flow as $\hbar\to 0$ while retaining exact quantum corrections in the Heisenberg generator. For coherent pump inputs and an initially empty output mode, we prove that quantum and classical output intensities agree at $O(t^2)$ and separate universally at fourth order, $J_\hbar(t)-J_{\cl}(t) = -\frac{|g|^4}{3}D_{\mathbf{r}}(x;\hbar)\,t^4 + O(t^6)$, with $D_{\mathbf{r}}(x;\hbar)>0$ for every nonlinear process ($\sum_j r_j\ge 2$). Uniform-in-time remainder bounds extend this deficit to classical mixtures such as thermal light, and we interpret its phenomenology via spontaneous multi-photon back-conversion and discrete photon depletion.
\end{abstract}

\section{Introduction}

Resonant frequency conversion---the coherent combination of $r_1,\ldots,r_d$ photons from $d$ pump modes into a single photon of an output mode---is a cornerstone of nonlinear optics, encompassing sum-frequency generation (SFG, $\mathbf{r}=(1,1)$), second-harmonic generation (SHG, $\mathbf{r}=(2)$), and higher-order harmonic or wave-mixing processes. In the classical limit, lossless conversion is governed by polynomial coupled-mode equations constrained by the Manley--Rowe power relations~\cite{ManleyRowe1956}. In the quantum regime, the corresponding interaction Hamiltonians are unbounded polynomials of degree $R+1\ge 3$ in bosonic creation and annihilation operators. Early quantum-optical studies established finite-block reductions for the trilinear Hamiltonian~\cite{WallsBarakat1970} and short-time perturbative expansions for coherent-state SHG~\cite{KozierowskiTanas1977}; more recent work has developed analytic Heisenberg-picture and diagrammatic treatments of pump depletion~\cite{XingRalph2023,Chesi2023} alongside experimental and architectural realizations in trapped ions and mesoscopic nonlinear photonics~\cite{Ding2018,Yanagimoto2023}. Two structural questions remain central: first, how to organize the algebra, Hilbert-space domain theory, and classical limit without conflating distinct structures; and second, how the earliest observable departure from classical coupled-mode dynamics behaves across general nonlinear stoichiometries.

The purpose of this paper is to give a clean, self-contained mathematical framework for finite-mode resonant conversion and to establish a universal short-time quantum correction. The framework cleanly separates three ingredients:
\begin{enumerate}
\item \textbf{Kinematics:} the unital polynomial CCR $*$-algebra $\mathcal{A}_\hbar$ and its vacuum GNS representation on bosonic Fock space.
\item \textbf{Dynamics:} a Hermitian interaction Hamiltonian $H$ of grade zero with respect to the $\Z^d$-grading determined by the quantum Manley--Rowe charges, which reduces $H$ to a direct sum of finite Hermitian matrices and makes essential self-adjointness immediate.
\item \textbf{Classical approximation:} Berezin--Wick symbols~\cite{Berezin1975} equipped with their associative star product $\star_\hbar$, whose $\hbar\to 0$ limit yields the classical Poisson algebra and global coupled-mode flow.
\end{enumerate}

Within this setting, we compare the quantum scaled output intensity $J_\hbar(t)$, defined by $\langle\Psi_\alpha|U(t)^* a_0^\dagger a_0 U(t)|\Psi_\alpha\rangle$, with the classical output $J_{\cl}(t)=|z_0(t)|^2$ starting from coherent pump inputs $|\alpha_1,\ldots,\alpha_d\rangle$~\cite{Glauber1963} and an empty output mode $|0\rangle_0$. Our main result (Theorem~\ref{thm:quartic-deficit}) shows that while leading-order conversion agrees identically ($J_\hbar(t)=J_{\cl}(t)+O(t^4)$), every nonlinear process ($R=\sum_{j=1}^d r_j \ge 2$) exhibits a strictly negative quartic correction:
\[
J_\hbar(t)-J_{\cl}(t) = -\frac{|g|^4}{3}\,D_{\mathbf{r}}(x;\hbar)\,t^4 + O(t^6),
\qquad
D_{\mathbf{r}}(x;\hbar) > 0,
\]
where $x_j=|\alpha_j|^2$ are the initial classical intensities. In contrast, linear frequency conversion ($R=1$) has $D_{(1)}\equiv 0$ and $J_\hbar(t)=J_{\cl}(t)$ for all $t$.

While short-time $O(t^4)$ expansions for specific quadratic processes such as SHG and SFG are classic in quantum optics~\cite{KozierowskiTanas1977,Chesi2023}, the contribution of this paper is threefold: (i) a self-contained algebraic and operator-domain foundation in which the Manley--Rowe grading guarantees essential self-adjointness at arbitrary polynomial degree $R+1$ (in contrast to non-resonant higher-order bosonic operators~\cite{FischerBurgarthLonigro2025}); (ii) a unified closed-form deficit theorem for arbitrary multi-mode stoichiometry $\mathbf{r}$ accompanied by global-in-time polynomial remainder bounds that rigorously justify extending the expansion to unbounded classical mixtures such as thermal light (Corollary~\ref{cor:mixtures}); and (iii) a transparent physical phenomenology (Section~\ref{sec:phenomenology}) showing two complementary mechanisms behind the deficit. In the Heisenberg and Wick-symbol picture, the deficit is literally the non-classical excess of the pump commutator $\hbar^{-1}[A,A^\dagger]$ (with $A=\prod_j a_j^{r_j}$), representing \emph{spontaneous (vacuum-seeded) multi-photon back-conversion} of newly generated output photons back into the pump modes. In the Fock-sector picture, it arises from the asymmetry between discrete pump depletion on the upward transition and bosonic enhancement on the downward transition, which averages over coherent inputs to the non-Gaussian excess of the transition-rate variance $\Var(F_{\mathbf{p}})$.

\medskip
\noindent\textbf{Conventions.} Throughout, $\N=\{0,1,2,\ldots\}$ denotes the nonnegative integers and $\Z_{>0}=\{1,2,\ldots\}$ the positive integers. For multi-indices $\mathbf{u}=(u_0,\ldots,u_d)\in\N^{d+1}$ (or $\mathbf{k}=(k_1,\ldots,k_d)\in\N^d$), we use standard notation $|\mathbf{u}|=\sum_j u_j$, $\mathbf{u}!=\prod_j u_j!$, $z^{\mathbf{u}}=\prod_j z_j^{u_j}$, and $\mathbf{k}\le \mathbf{r}$ componentwise. For $n\in\N$ and $r\in\N$, the falling factorial is
\[
n^{\underline{r}} = n(n-1)\cdots(n-r+1), \qquad n^{\underline{0}} = 1,
\]
with $n^{\underline{r}}=0$ whenever $n<r$.

\section{Resonant CCR algebras, Manley--Rowe grading, and GNS Fock space}

We consider $d+1$ bosonic modes in a lossless, perfectly resonant interaction picture, with all spatial overlap integrals and conventional symmetry factors absorbed into a single complex coupling constant $g\in\C$. Retaining $\hbar>0$ makes the classical limit transparent; setting $\hbar=1$ recovers standard photon-number units.

\begin{definition}[Polynomial CCR algebra]
For $\hbar>0$, let $\mathcal{A}_\hbar$ be the unital associative $*$-algebra over $\C$ generated by $a_0,\ldots,a_d$ and their adjoints $a_0^\dagger,\ldots,a_d^\dagger$ (with involution $a_j^*=a_j^\dagger$), subject to the canonical commutation relations
\begin{equation}\label{eq:ccr}
[a_j,a_k^\dagger]=\hbar\delta_{jk}1,
\qquad
[a_j,a_k]=[a_j^\dagger,a_k^\dagger]=0,
\qquad
0\le j,k\le d.
\end{equation}
\end{definition}

Note that $\mathcal{A}_\hbar$ is the unbounded polynomial CCR $*$-algebra, not the bounded Weyl $C^*$-algebra. Mode $0$ designates the output mode and modes $1,\ldots,d$ designate the input (pump) modes. Fix a stoichiometry vector $\mathbf{r}=(r_1,\ldots,r_d)\in\Z_{>0}^d$ and set
\begin{equation}\label{eq:hamiltonian}
R = \sum_{j=1}^d r_j,
\qquad
A_{\mathbf{r}} = \prod_{j=1}^d a_j^{r_j},
\qquad
X_{\mathbf{r}} = a_0^\dagger A_{\mathbf{r}} = a_0^\dagger \prod_{j=1}^d a_j^{r_j},
\qquad
H = g X_{\mathbf{r}} + \overline{g} X_{\mathbf{r}}^\dagger.
\end{equation}
The cases $\mathbf{r}=(1,1)$ and $\mathbf{r}=(2)$ describe nondegenerate sum-frequency generation (SFG) and degenerate second-harmonic generation (SHG), respectively, while $\mathbf{r}=(1)$ ($d=1$) is linear frequency conversion (a two-mode beam splitter).

Define the mode number operators and the quantum Manley--Rowe conserved charges~\cite{ManleyRowe1956} by
\begin{equation}\label{eq:charges}
N_j = \hbar^{-1} a_j^\dagger a_j \quad (0\le j\le d),
\qquad
Q_j = N_j + r_j N_0 \quad (1\le j\le d).
\end{equation}
From~\eqref{eq:ccr} one checks immediately that $[N_k,a_k^\dagger]=a_k^\dagger$ and $[N_k,a_k]=-a_k$, while $[N_k,a_\ell]=[N_k,a_\ell^\dagger]=0$ for $k\neq\ell$. Consequently,
\[
[Q_j, a_k^\dagger] = \delta_{jk} a_k^\dagger \quad (1\le k\le d),
\qquad
[Q_j, a_0^\dagger] = r_j a_0^\dagger,
\]
and $[Q_j, a_k] = -[Q_j, a_k^\dagger]^*$ for all $0\le k\le d$.

We therefore equip $\mathcal{A}_\hbar$ with a $\Z^d$-grading by assigning degrees to the generators:
\begin{equation}\label{eq:grading}
\deg(a_j^\dagger) = e_j \quad (1\le j\le d),
\qquad
\deg(a_0^\dagger) = \mathbf{r},
\qquad
\deg(a_j) = -\deg(a_j^\dagger) \quad (0\le j\le d),
\end{equation}
where $e_1,\ldots,e_d$ is the standard basis of $\Z^d$. Because each defining commutator $[a_j,a_k^\dagger]-\hbar\delta_{jk}1$ is homogeneous of degree $0$ (when $j=k$, $\deg(a_j)+\deg(a_j^\dagger)=0=\deg(1)$; when $j\neq k$, the relation is $[a_j,a_k^\dagger]=0$), the grading descends to $\mathcal{A}_\hbar$ and satisfies
\[
\mathcal{A}_\hbar = \bigoplus_{\gamma\in\Z^d} \mathcal{A}_{\hbar,\gamma},
\qquad
\mathcal{A}_{\hbar,\gamma}\mathcal{A}_{\hbar,\eta}\subseteq \mathcal{A}_{\hbar,\gamma+\eta},
\qquad
(\mathcal{A}_{\hbar,\gamma})^* = \mathcal{A}_{\hbar,-\gamma}.
\]
Since each $\ad_{Q_j}$ is a derivation of $\mathcal{A}_\hbar$, the homogeneous components are characterized intrinsically by the Manley--Rowe charges:
\[
\mathcal{A}_{\hbar,\gamma} = \{ B\in\mathcal{A}_\hbar : [Q_j, B] = \gamma_j B \text{ for all } 1\le j\le d \}.
\]
In particular,
\[
\deg(X_{\mathbf{r}}) = \mathbf{r} - \sum_{j=1}^d r_j e_j = 0,
\qquad
\deg(X_{\mathbf{r}}^\dagger) = 0,
\qquad
[Q_j, H] = 0 \quad (1\le j\le d).
\]

\begin{remark}[Resonance as a charge-zero interaction]
The interaction $X_{\mathbf{r}}$ does \emph{not} have grade zero under the full $\Z^{d+1}$-grading generated by the individual number operators $(N_0,\ldots,N_d)$: its occupation change is $(+1,-r_1,\ldots,-r_d)$. Rather, resonance is expressed by $H$ having grade zero under the reduced $\Z^d$-grading generated by $(Q_1,\ldots,Q_d)$, rather than by defining an associative multiplication of optical modes themselves. Moreover, each homogeneous component $\mathcal{A}_{\hbar,\gamma}$ is infinite-dimensional as a vector space (for instance, $\mathcal{A}_{\hbar,0}$ contains all polynomials in $N_0,\ldots,N_d$); finite-dimensionality appears in the simultaneous charge eigenspaces of the Fock representation, not in the abstract algebra.
\end{remark}

\subsection*{Vacuum GNS representation}

By repeated application of the commutation relation $a_j a_j^\dagger = a_j^\dagger a_j + \hbar 1$, every element of $\mathcal{A}_\hbar$ can be written as a finite linear combination of normal-ordered monomials $(a^\dagger)^{\mathbf{u}} a^{\mathbf{v}}$ ($\mathbf{u},\mathbf{v}\in\N^{d+1}$). That these monomials are linearly independent--hence form a vector-space basis of $\mathcal{A}_\hbar$--follows from the standard Poincar\'e--Birkhoff--Witt theorem for the Heisenberg Lie algebra (or directly from the faithful Bargmann--Fock representation on $\C[w_0,\ldots,w_d]$ where $a_j^\dagger$ acts as multiplication by $w_j$ and $a_j$ as $\hbar\partial_{w_j}$).

Define the linear functional $\varphi\colon\mathcal{A}_\hbar\to\C$ on the normal-ordered basis by
\begin{equation}\label{eq:vacuum-state}
\varphi\bigl((a^\dagger)^{\mathbf{u}} a^{\mathbf{v}}\bigr)
=
\begin{cases}
1, & \mathbf{u}=\mathbf{v}=0,\\
0, & \text{otherwise.}
\end{cases}
\end{equation}

\begin{proposition}[Vacuum GNS representation]\label{prop:gns}
The functional $\varphi$ is a state on $\mathcal{A}_\hbar$: $\varphi(1)=1$ and for any $B=\sum_{\mathbf{u},\mathbf{v}} c_{\mathbf{u}\mathbf{v}}(a^\dagger)^{\mathbf{u}} a^{\mathbf{v}}\in\mathcal{A}_\hbar$,
\begin{equation}\label{eq:positivity}
\varphi(B^* B) = \sum_{\mathbf{u}\in\N^{d+1}} \hbar^{|\mathbf{u}|}\mathbf{u}!\,|c_{\mathbf{u}0}|^2 \ge 0.
\end{equation}
Its GNS Hilbert space is the bosonic Fock space $\mathcal{F}$ with orthonormal basis
\begin{equation}\label{eq:fock-basis}
|\mathbf{n}\rangle = \frac{[(a^\dagger)^{\mathbf{n}}]}{\sqrt{\hbar^{|\mathbf{n}|}\mathbf{n}!}},
\qquad \mathbf{n}\in\N^{d+1},
\end{equation}
and vacuum vector $\Omega=[1]=|\mathbf{0}\rangle$. The GNS representation acts on the common dense invariant domain $\mathcal{D}_{\fin}=\operatorname{span}\{|\mathbf{n}\rangle : \mathbf{n}\in\N^{d+1}\}$ via
\begin{equation}\label{eq:ladder}
a_j^\dagger |\mathbf{n}\rangle = \sqrt{\hbar(n_j+1)}\,|\mathbf{n}+e_j\rangle,
\qquad
a_j |\mathbf{n}\rangle = \sqrt{\hbar n_j}\,|\mathbf{n}-e_j\rangle,
\end{equation}
where the right-hand side of the second formula is $0$ when $n_j=0$.
\end{proposition}

\begin{proof}
Write $B^* = \sum_{\mathbf{u}',\mathbf{v}'} \overline{c_{\mathbf{u}'\mathbf{v}'}} (a^\dagger)^{\mathbf{v}'} a^{\mathbf{u}'}$, so that
\[
B^* B = \sum_{\mathbf{u},\mathbf{v},\mathbf{u}',\mathbf{v}'} \overline{c_{\mathbf{u}'\mathbf{v}'}}\,c_{\mathbf{u}\mathbf{v}}\,(a^\dagger)^{\mathbf{v}'} a^{\mathbf{u}'} (a^\dagger)^{\mathbf{u}} a^{\mathbf{v}}.
\]
When $a^{\mathbf{u}'}(a^\dagger)^{\mathbf{u}}$ is brought into normal order, multiplying on the left by $(a^\dagger)^{\mathbf{v}'}$ and on the right by $a^{\mathbf{v}}$ preserves normal order and leaves every resulting monomial with at least $\mathbf{v}'$ creation factors and at least $\mathbf{v}$ annihilation factors. By~\eqref{eq:vacuum-state}, $\varphi\bigl((a^\dagger)^{\mathbf{v}'} a^{\mathbf{u}'}(a^\dagger)^{\mathbf{u}} a^{\mathbf{v}}\bigr)=0$ unless $\mathbf{v}'=\mathbf{v}=0$.

It remains to evaluate $\varphi\bigl(a^{\mathbf{u}'}(a^\dagger)^{\mathbf{u}}\bigr)$. Because distinct modes commute, this factors across modes:
\[
\varphi\bigl(a^{\mathbf{u}'}(a^\dagger)^{\mathbf{u}}\bigr) = \prod_{j=0}^d \varphi\bigl(a_j^{u'_j}(a_j^\dagger)^{u_j}\bigr).
\]
For a single mode, induction on $m\ge 0$ using $[a, (a^\dagger)^m] = \hbar m (a^\dagger)^{m-1}$ gives $a (a^\dagger)^m = (a^\dagger)^m a + \hbar m (a^\dagger)^{m-1}$. Applying $a$ repeatedly $n$ times and evaluating $\varphi$ shows that the constant term in the normal ordering of $a^n (a^\dagger)^m$ vanishes unless $n=m$, in which case it equals $\hbar^m m!$. Thus $\varphi\bigl(a^{\mathbf{u}'}(a^\dagger)^{\mathbf{u}}\bigr) = \delta_{\mathbf{u},\mathbf{u}'}\hbar^{|\mathbf{u}|}\mathbf{u}!$, which proves~\eqref{eq:positivity}.

The GNS left ideal of null elements is therefore
\[
\mathcal{N}_\varphi = \{ B\in\mathcal{A}_\hbar : \varphi(B^*B)=0 \} = \{ B\in\mathcal{A}_\hbar : c_{\mathbf{u}0}=0 \text{ for all }\mathbf{u} \} = \sum_{j=0}^d \mathcal{A}_\hbar a_j.
\]
Hence the quotient $\mathcal{A}_\hbar/\mathcal{N}_\varphi$ is spanned by the cosets $[(a^\dagger)^{\mathbf{n}}]$ ($\mathbf{n}\in\N^{d+1}$), with inner product $\langle [(a^\dagger)^{\mathbf{m}}], [(a^\dagger)^{\mathbf{n}}] \rangle = \varphi(a^{\mathbf{m}}(a^\dagger)^{\mathbf{n}}) = \delta_{\mathbf{m},\mathbf{n}}\hbar^{|\mathbf{n}|}\mathbf{n}!$. Normalizing gives the orthonormal basis~\eqref{eq:fock-basis}, whose linear span is $\mathcal{D}_{\fin}=\mathcal{A}_\hbar/\mathcal{N}_\varphi$ and whose completion is $\mathcal{F}$.

Finally, left multiplication on $\mathcal{A}_\hbar/\mathcal{N}_\varphi$ gives
\[
a_j^\dagger |\mathbf{n}\rangle = \frac{[(a^\dagger)^{\mathbf{n}+e_j}]}{\sqrt{\hbar^{|\mathbf{n}|}\mathbf{n}!}} = \sqrt{\hbar(n_j+1)}\,|\mathbf{n}+e_j\rangle,
\]
and, since $a_j(a^\dagger)^{\mathbf{n}} - \hbar n_j (a^\dagger)^{\mathbf{n}-e_j} = (a^\dagger)^{\mathbf{n}} a_j \in \mathcal{N}_\varphi$ (for $n_j\ge 1$, and $a_j(a^\dagger)^{\mathbf{n}}\in\mathcal{N}_\varphi$ for $n_j=0$),
\[
a_j |\mathbf{n}\rangle = \frac{\hbar n_j [(a^\dagger)^{\mathbf{n}-e_j}]}{\sqrt{\hbar^{|\mathbf{n}|}\mathbf{n}!}} = \sqrt{\hbar n_j}\,|\mathbf{n}-e_j\rangle,
\]
establishing~\eqref{eq:ladder}.
\end{proof}

Note that the GNS generators $a_j, a_j^\dagger$ are unbounded operators on $\mathcal{D}_{\fin}$ rather than elements of $B(\mathcal{F})$. Likewise, the algebra identity $1\in\mathcal{A}_\hbar$ and the Fock vacuum vector $\Omega=[1]\in\mathcal{F}$ (characterized by $a_j\Omega=0$) are distinct objects: in particular, $H\Omega=0$, so the vacuum supplies the representation, not the pumps; nontrivial conversion requires an excited initial state.

\section{Finite charge sectors and essential self-adjointness}

On the Fock basis~\eqref{eq:fock-basis}, each number operator acts diagonally as $N_j|\mathbf{n}\rangle = n_j|\mathbf{n}\rangle$, so the conserved charges $Q_j = N_j + r_j N_0$ ($1\le j\le d$) act simultaneously with integer eigenvalues $p_j = n_j + r_j n_0 \in \N$. Conversely, specifying $\mathbf{p}=(p_1,\ldots,p_d)\in\N^d$ and the output occupation $k=n_0\in\N$ uniquely determines $n_j = p_j - r_j k$, which is nonnegative for all $j$ if and only if
\[
0 \le k \le L_{\mathbf{p}},
\qquad
L_{\mathbf{p}} := \min_{1\le j\le d} \left\lfloor \frac{p_j}{r_j} \right\rfloor.
\]
For each $\mathbf{p}\in\N^d$, define the simultaneous charge eigenspace
\[
\mathcal{H}_{\mathbf{p}}
=
\operatorname{span}\left\{
|k;\mathbf{p}\rangle := |k\rangle_0 \bigotimes_{j=1}^d |p_j - r_j k\rangle_j : 0\le k\le L_{\mathbf{p}}
\right\}.
\]
Because every Fock basis vector $|\mathbf{n}\rangle$ belongs to a unique sector $\mathcal{H}_{\mathbf{p}}$ (with $p_j=n_j+r_j n_0$), Fock space decomposes into an orthogonal Hilbert-space direct sum of finite-dimensional subspaces:
\begin{equation}\label{eq:sector-decomp}
\mathcal{F} = \bigoplus_{\mathbf{p}\in\N^d} \mathcal{H}_{\mathbf{p}},
\qquad
\dim\mathcal{H}_{\mathbf{p}} = L_{\mathbf{p}}+1 < \infty.
\end{equation}
Crucially, because each $\mathcal{H}_{\mathbf{p}}$ is spanned by finitely many Fock states, the dense domain $\mathcal{D}_{\fin}$ coincides precisely with the algebraic direct sum $\bigoplus_{\mathbf{p}\in\N^d}^{\mathrm{alg}}\mathcal{H}_{\mathbf{p}}$ of vectors supported on finitely many charge sectors.

Let us compute the matrix of $H$ on $\mathcal{H}_{\mathbf{p}}$. By~\eqref{eq:ladder}, applying $a_j^{r_j}$ to $|n_j\rangle_j$ yields $\hbar^{r_j/2}\sqrt{n_j^{\underline{r_j}}}\,|n_j-r_j\rangle_j$ (vanishing if $n_j<r_j$), while $a_0^\dagger|k\rangle_0 = \sqrt{\hbar(k+1)}\,|k+1\rangle_0$. Hence $X_{\mathbf{r}}$ preserves each $\mathcal{H}_{\mathbf{p}}$ and acts as a finite weighted shift:
\begin{equation}\label{eq:weighted-shift}
X_{\mathbf{r}}|k;\mathbf{p}\rangle = \hbar^{(R+1)/2} b_k |k+1;\mathbf{p}\rangle \quad (0\le k < L_{\mathbf{p}}),
\qquad
X_{\mathbf{r}}|L_{\mathbf{p}};\mathbf{p}\rangle = 0,
\end{equation}
with nonnegative weights $b_k = b_k(\mathbf{p})$ given by
\begin{equation}\label{eq:bk}
b_k^2 = (k+1)\prod_{j=1}^d (p_j - r_j k)^{\underline{r_j}}.
\end{equation}
Note that for $k=L_{\mathbf{p}}$, at least one $j$ satisfies $p_j - r_j L_{\mathbf{p}} < r_j$, so formula~\eqref{eq:bk} automatically gives $b_{L_{\mathbf{p}}}=0$. Taking adjoints,
\[
X_{\mathbf{r}}^\dagger |k;\mathbf{p}\rangle = \hbar^{(R+1)/2} b_{k-1} |k-1;\mathbf{p}\rangle \quad (1\le k \le L_{\mathbf{p}}),
\qquad
X_{\mathbf{r}}^\dagger |0;\mathbf{p}\rangle = 0.
\]
Consequently, on every charge sector $\mathcal{H}_{\mathbf{p}}$, the restriction $H_{\mathbf{p}} := H|_{\mathcal{H}_{\mathbf{p}}}$ is an $(L_{\mathbf{p}}+1)\times(L_{\mathbf{p}}+1)$ Hermitian tridiagonal matrix with zero diagonal, subdiagonal entries $g\hbar^{(R+1)/2}b_k$, and superdiagonal entries $\overline{g}\hbar^{(R+1)/2}b_k$.

\begin{proposition}[Essential self-adjointness and sector reduction]\label{prop:esa}
The Hamiltonian $H$ is essentially self-adjoint on $\mathcal{D}_{\fin}$. Its unique self-adjoint closure $\overline{H}$ generates a strongly continuous unitary group
\[
U(t) = e^{-it\overline{H}/\hbar} = \bigoplus_{\mathbf{p}\in\N^d} e^{-it H_{\mathbf{p}}/\hbar}, \qquad t\in\R,
\]
which preserves every charge sector $\mathcal{H}_{\mathbf{p}}$. More generally, the same conclusion holds for any symmetric grade-zero polynomial $S\in\mathcal{A}_{\hbar,0}$ ($S^*=S$).
\end{proposition}

\begin{proof}
Let $S\in\mathcal{A}_{\hbar,0}$ be symmetric ($S^*=S$); in particular, this covers $S=H$. Since $[Q_j,S]=0$ for all $1\le j\le d$, any vector $\psi\in\mathcal{H}_{\mathbf{p}}$ satisfies $Q_j(S\psi)=S(Q_j\psi)=p_j S\psi$, so $S(\mathcal{H}_{\mathbf{p}})\subseteq\mathcal{H}_{\mathbf{p}}$. Because $\dim\mathcal{H}_{\mathbf{p}}<\infty$ and $S$ is symmetric on $\mathcal{D}_{\fin}$, each restriction $S_{\mathbf{p}}:=S|_{\mathcal{H}_{\mathbf{p}}}$ is a bounded self-adjoint operator on $\mathcal{H}_{\mathbf{p}}$.

Define the direct-sum operator $S_\oplus := \bigoplus_{\mathbf{p}\in\N^d} S_{\mathbf{p}}$ on the domain
\[
\Dom(S_\oplus) = \left\{ \psi = \bigoplus_{\mathbf{p}\in\N^d} \psi_{\mathbf{p}} \in \mathcal{F} : \sum_{\mathbf{p}\in\N^d} \|S_{\mathbf{p}}\psi_{\mathbf{p}}\|^2 < \infty \right\},
\qquad
(S_\oplus\psi)_{\mathbf{p}} = S_{\mathbf{p}}\psi_{\mathbf{p}}.
\]
Clearly $S_\oplus$ is symmetric and extends $S|_{\mathcal{D}_{\fin}}$. To check that $S_\oplus$ is self-adjoint, let $\eta\in\Dom(S_\oplus^*)$ and let $\phi\in\mathcal{H}_{\mathbf{p}}\subset\Dom(S_\oplus)$. Then
\[
\langle \eta_{\mathbf{p}}, S_{\mathbf{p}}\phi \rangle = \langle \eta, S_\oplus\phi \rangle = \langle S_\oplus^*\eta, \phi \rangle = \langle (S_\oplus^*\eta)_{\mathbf{p}}, \phi \rangle.
\]
Because $S_{\mathbf{p}}$ is self-adjoint on $\mathcal{H}_{\mathbf{p}}$, we obtain $(S_\oplus^*\eta)_{\mathbf{p}} = S_{\mathbf{p}}\eta_{\mathbf{p}}$ for every $\mathbf{p}\in\N^d$. Consequently, $\sum_{\mathbf{p}} \|S_{\mathbf{p}}\eta_{\mathbf{p}}\|^2 = \|S_\oplus^*\eta\|^2 < \infty$, so $\eta\in\Dom(S_\oplus)$ and $S_\oplus^*\eta = S_\oplus\eta$. Thus $S_\oplus$ is self-adjoint.

Finally, for any $\psi\in\Dom(S_\oplus)$ and any finite subset $F\subset\N^d$, the truncation $\psi_F := \bigoplus_{\mathbf{p}\in F}\psi_{\mathbf{p}}$ lies in $\bigoplus_{\mathbf{p}}^{\mathrm{alg}}\mathcal{H}_{\mathbf{p}}=\mathcal{D}_{\fin}$, and its graph-norm distance to $\psi$ is
\[
\|\psi-\psi_F\|^2 + \|S_\oplus(\psi-\psi_F)\|^2
=
\sum_{\mathbf{p}\notin F} \bigl(\|\psi_{\mathbf{p}}\|^2 + \|S_{\mathbf{p}}\psi_{\mathbf{p}}\|^2\bigr),
\]
which can be made arbitrarily small by choosing $F$ sufficiently large. Therefore $\mathcal{D}_{\fin}$ is a core for $S_\oplus$, i.e., $\overline{S|_{\mathcal{D}_{\fin}}} = S_\oplus$ is self-adjoint. By functional calculus on orthogonal direct sums, $e^{-it\overline{H}/\hbar} = \bigoplus_{\mathbf{p}\in\N^d} e^{-it H_{\mathbf{p}}/\hbar}$.
\end{proof}

Thus the Manley--Rowe grading does more than catalog selection rules (as in the classic finite-block diagonalization of the trilinear model~\cite{WallsBarakat1970}): it supplies a direct, completely elementary domain proof for nonlinear bosonic Hamiltonians of arbitrarily high polynomial degree, including extensions with detuning ($\Delta N_0$) or Kerr self- and cross-phase modulation ($\sum_{j,k}\chi_{jk}N_j N_k$), all of which have grade zero. This stands in sharp contrast to non-resonant higher-order bosonic interactions such as $\xi(a^\dagger)^k + \bar{\xi}a^k$ ($k\ge 3$), which lack finite-dimensional invariant sectors and fail to be essentially self-adjoint on $\mathcal{D}_{\fin}$ unless regularized by sufficiently strong number-operator terms~\cite{FischerBurgarthLonigro2025}.

\section{Berezin--Wick symbols and the classical limit}

To connect the quantum algebra $\mathcal{A}_\hbar$ to classical coupled-mode dynamics, we use the coherent-state (Berezin--Wick) symbol calculus~\cite{Glauber1963,Berezin1975}. For $z=(z_0,z_1,\ldots,z_d)\in\C^{d+1}$, the normalized coherent state in $\mathcal{F}$ is
\begin{equation}\label{eq:coherent-state}
|z\rangle = e^{-\|z\|^2/(2\hbar)} \sum_{\mathbf{n}\in\N^{d+1}} \frac{z^{\mathbf{n}}}{\sqrt{\hbar^{|\mathbf{n}|}\mathbf{n}!}}\,|\mathbf{n}\rangle,
\qquad
\|z\|^2 = \sum_{j=0}^d |z_j|^2.
\end{equation}
From~\eqref{eq:ladder} one verifies immediately that $|z\rangle$ belongs to the domain of every polynomial in $a_j,a_j^\dagger$ (since $\sum_{\mathbf{n}} (|\mathbf{n}|+1)^m |z|^{2\mathbf{n}}/(\hbar^{|\mathbf{n}|}\mathbf{n}!) < \infty$ for all $m\in\N$), that $\langle z|z\rangle=1$, and that
\[
a_j |z\rangle = z_j |z\rangle,
\qquad
\langle z| a_j^\dagger = \bar{z}_j \langle z|,
\qquad 0\le j\le d.
\]
The \textbf{Wick symbol} of an element $B\in\mathcal{A}_\hbar$ is the polynomial function on $\C^{d+1}$ defined by
\[
\sigma_\hbar(B)(z,\bar{z}) = \langle z|B|z\rangle.
\]
On the normal-ordered basis,
\[
\sigma_\hbar\bigl((a^\dagger)^{\mathbf{u}} a^{\mathbf{v}}\bigr)(z,\bar{z}) = \bar{z}^{\mathbf{u}} z^{\mathbf{v}}.
\]
Hence $\sigma_\hbar$ is a linear isomorphism from $\mathcal{A}_\hbar$ onto the space $\C[z,\bar{z}]$ of polynomials in $z_0,\ldots,z_d$ and $\bar{z}_0,\ldots,\bar{z}_d$, sending $B^*$ to $\overline{\sigma_\hbar(B)}$. However, $\sigma_\hbar$ is \emph{not} a homomorphism for pointwise multiplication; instead, operator multiplication pulls back to the Berezin--Wick star product.

\begin{proposition}[Wick star product and exact Heisenberg generator]\label{prop:wick}
For all $B,C\in\mathcal{A}_\hbar$,
\begin{equation}\label{eq:star-product}
\sigma_\hbar(BC) = \sigma_\hbar(B)\star_\hbar \sigma_\hbar(C),
\end{equation}
where for $f,k\in\C[z,\bar{z}]$ the finite sum
\begin{equation}\label{eq:star-def}
(f\star_\hbar k)(z,\bar{z})
=
\sum_{\boldsymbol{\nu}\in\N^{d+1}}
\frac{\hbar^{|\boldsymbol{\nu}|}}{\boldsymbol{\nu}!}
(\partial_z^{\boldsymbol{\nu}} f)\,(\partial_{\bar{z}}^{\boldsymbol{\nu}} k)
\end{equation}
defines an associative product on $\C[z,\bar{z}]$. For the resonant Hamiltonian~\eqref{eq:hamiltonian}, with classical symbol
\begin{equation}\label{eq:classical-H}
h(z,\bar{z}) = \sigma_\hbar(H)(z,\bar{z}) = g\bar{z}_0 z^{\mathbf{r}} + \overline{g} z_0 \bar{z}^{\mathbf{r}}
\qquad
\Bigl(z^{\mathbf{r}} := \prod_{j=1}^d z_j^{r_j}\Bigr),
\end{equation}
and Poisson bracket
\begin{equation}\label{eq:poisson}
\{f,k\} = -i \sum_{j=0}^d \bigl(\partial_{z_j} f\,\partial_{\bar{z}_j} k - \partial_{\bar{z}_j} f\,\partial_{z_j} k\bigr),
\end{equation}
the Wick symbol of the Heisenberg generator $\mathcal{L}_\hbar f := \sigma_\hbar\bigl(\frac{i}{\hbar}[H,B]\bigr)$ (where $f=\sigma_\hbar(B)$) is given exactly by
\begin{equation}\label{eq:exact-heisenberg}
\mathcal{L}_\hbar f
=
\frac{i}{\hbar}(h\star_\hbar f - f\star_\hbar h)
=
\{f,h\}
+
i\sum_{\substack{0\le\boldsymbol{\nu}\le\mathbf{r}\\ |\boldsymbol{\nu}|\ge 2}}
\hbar^{|\boldsymbol{\nu}|-1} \binom{\mathbf{r}}{\boldsymbol{\nu}}
\left(
g\bar{z}_0 z^{\mathbf{r}-\boldsymbol{\nu}} \partial_{\bar{z}}^{\boldsymbol{\nu}} f
-
\overline{g} z_0 \bar{z}^{\mathbf{r}-\boldsymbol{\nu}} \partial_z^{\boldsymbol{\nu}} f
\right),
\end{equation}
where $\binom{\mathbf{r}}{\boldsymbol{\nu}} = \prod_{j=1}^d \binom{r_j}{\nu_j}$ and the derivatives act on the pump variables $z_1,\ldots,z_d$.
\end{proposition}

\begin{proof}
By bilinearity it suffices to verify~\eqref{eq:star-product} on normal-ordered monomials $B=(a^\dagger)^{\mathbf{u}}a^{\mathbf{v}}$ and $C=(a^\dagger)^{\mathbf{u}'}a^{\mathbf{v}'}$. For a single mode, induction on $m$ and $n$ using $[a,a^\dagger]=\hbar 1$ gives the standard Wick normal-ordering identity
\begin{equation}\label{eq:single-mode-wick}
a^m (a^\dagger)^n = \sum_{\nu=0}^{\min(m,n)} \frac{\hbar^\nu}{\nu!}\,m^{\underline{\nu}}\,n^{\underline{\nu}}\,(a^\dagger)^{n-\nu} a^{m-\nu}.
\end{equation}
(Indeed, for $m=1$ this is $a(a^\dagger)^n = (a^\dagger)^n a + \hbar n (a^\dagger)^{n-1}$, and multiplying on the left by $a$ advances $m$ to $m+1$ via Pascal's identity for $\binom{m}{\nu}$.) Taking the product of~\eqref{eq:single-mode-wick} across all $d+1$ commuting modes yields
\[
BC = (a^\dagger)^{\mathbf{u}}\,a^{\mathbf{v}}(a^\dagger)^{\mathbf{u}'}\,a^{\mathbf{v}'}
=
\sum_{\boldsymbol{\nu}\in\N^{d+1}} \frac{\hbar^{|\boldsymbol{\nu}|}}{\boldsymbol{\nu}!}\,\mathbf{v}^{\underline{\boldsymbol{\nu}}}\,(\mathbf{u}')^{\underline{\boldsymbol{\nu}}}\,(a^\dagger)^{\mathbf{u}+\mathbf{u}'-\boldsymbol{\nu}} a^{\mathbf{v}+\mathbf{v}'-\boldsymbol{\nu}},
\]
where terms with $\nu_j > \min(v_j,u'_j)$ vanish automatically. Applying $\sigma_\hbar$ and observing that $\partial_z^{\boldsymbol{\nu}}(\bar{z}^{\mathbf{u}}z^{\mathbf{v}}) = \mathbf{v}^{\underline{\boldsymbol{\nu}}} \bar{z}^{\mathbf{u}} z^{\mathbf{v}-\boldsymbol{\nu}}$ while $\partial_{\bar{z}}^{\boldsymbol{\nu}}(\bar{z}^{\mathbf{u}'}z^{\mathbf{v}'}) = (\mathbf{u}')^{\underline{\boldsymbol{\nu}}} \bar{z}^{\mathbf{u}'-\boldsymbol{\nu}} z^{\mathbf{v}'}$ gives
\[
\sigma_\hbar(BC) = \sum_{\boldsymbol{\nu}\in\N^{d+1}} \frac{\hbar^{|\boldsymbol{\nu}|}}{\boldsymbol{\nu}!} \bigl(\partial_z^{\boldsymbol{\nu}}(\bar{z}^{\mathbf{u}}z^{\mathbf{v}})\bigr)\bigl(\partial_{\bar{z}}^{\boldsymbol{\nu}}(\bar{z}^{\mathbf{u}'}z^{\mathbf{v}'})\bigr)
= \sigma_\hbar(B)\star_\hbar\sigma_\hbar(C).
\]

For~\eqref{eq:exact-heisenberg}, expanding $h\star_\hbar f - f\star_\hbar h$ using~\eqref{eq:star-def} cancels the $\boldsymbol{\nu}=0$ term $hf-fh=0$. The $|\boldsymbol{\nu}|=1$ terms contribute
\[
\frac{i}{\hbar}\cdot\hbar \sum_{j=0}^d \bigl(\partial_{z_j}h\,\partial_{\bar{z}_j}f - \partial_{z_j}f\,\partial_{\bar{z}_j}h\bigr)
=
-i\sum_{j=0}^d \bigl(\partial_{z_j}f\,\partial_{\bar{z}_j}h - \partial_{\bar{z}_j}f\,\partial_{z_j}h\bigr)
=
\{f,h\}.
\]
For $|\boldsymbol{\nu}|\ge 2$, the term $g\bar{z}_0 z^{\mathbf{r}}$ in $h$ has no $z_0$-dependence and $\partial_z^{\boldsymbol{\nu}}(z^{\mathbf{r}}) = \mathbf{r}^{\underline{\boldsymbol{\nu}}} z^{\mathbf{r}-\boldsymbol{\nu}}$ for $0\le\boldsymbol{\nu}\le\mathbf{r}$ (with $\nu_0=0$), while $\overline{g}z_0\bar{z}^{\mathbf{r}}$ is linear in $z_0$ and independent of $z_1,\ldots,z_d$, so all its $z$-derivatives of order $\ge 2$ vanish. Similarly, the only $\bar{z}$-derivatives of $h$ of order $\ge 2$ come from $\overline{g}z_0\bar{z}^{\mathbf{r}}$. Since $\mathbf{r}^{\underline{\boldsymbol{\nu}}}/\boldsymbol{\nu}! = \binom{\mathbf{r}}{\boldsymbol{\nu}}$, substituting into $\frac{i}{\hbar}(h\star_\hbar f - f\star_\hbar h)$ gives~\eqref{eq:exact-heisenberg}.
\end{proof}

For the two quadratic optical processes ($R=2$), the quantum correction in~\eqref{eq:exact-heisenberg} has a single $O(\hbar)$ differential term:
\begin{align}
\text{SFG }\mathbf{r}=(1,1): \qquad
\mathcal{L}_\hbar f &= \{f,h\} + i\hbar\bigl(g\bar{z}_0\,\partial_{\bar{z}_1}\partial_{\bar{z}_2} f - \overline{g}z_0\,\partial_{z_1}\partial_{z_2} f\bigr),
\label{eq:L-sfg}\\
\text{SHG }\mathbf{r}=(2): \qquad
\mathcal{L}_\hbar f &= \{f,h\} + i\hbar\bigl(g\bar{z}_0\,\partial_{\bar{z}_1}^2 f - \overline{g}z_0\,\partial_{z_1}^2 f\bigr).
\label{eq:L-shg}
\end{align}
For linear conversion ($\mathbf{r}=(1)$, $R=1$), the sum over $|\boldsymbol{\nu}|\ge 2$ is empty and $\mathcal{L}_\hbar f = \{f,h\}$ holds \emph{identically} without $\hbar$-corrections.

Taking the $\hbar\to 0$ limit of the Wick calculus recovers the classical commutative algebra $\C[z,\bar{z}]$ with Poisson bracket~\eqref{eq:poisson} and Hamilton's coupled-mode equations:
\begin{equation}\label{eq:classical-ode}
\dot{z}_j = \{z_j, h\} = -i\,\partial_{\bar{z}_j} h,
\qquad 0\le j\le d,
\end{equation}
explicitly
\[
\dot{z}_0 = -i g \prod_{j=1}^d z_j^{r_j},
\qquad
\dot{z}_j = -i \overline{g}\,r_j z_0 \bar{z}_j^{r_j-1} \prod_{m\neq j} \bar{z}_m^{r_m} \quad (1\le j\le d).
\]
Along any solution of~\eqref{eq:classical-ode}, the classical Manley--Rowe invariants
\begin{equation}\label{eq:classical-mr}
q_j = |z_j|^2 + r_j |z_0|^2 \qquad (1\le j\le d)
\end{equation}
and the Hamiltonian $h(z,\bar{z})$ are conserved: indeed, $\{q_j, h\}=0$ follows from the same calculation as $[Q_j,H]=0$. Since each $q_j\ge 0$ is constant, every trajectory remains inside the compact region $\{z\in\C^{d+1} : |z_j|^2 + r_j|z_0|^2 = q_j\}$, so the smooth polynomial vector field~\eqref{eq:classical-ode} generates a \emph{global} real-analytic flow on $\C^{d+1}$. Note also that while $\mathcal{L}_\hbar$ acts within the polynomial algebra $\C[z,\bar{z}]$, the finite-time quantum Heisenberg evolution $A\mapsto U(t)^* A U(t)$ does not preserve $\mathcal{A}_\hbar$ whenever $R\ge 2$.

\section{A universal quartic quantum deficit}

We now compare the quantum and classical output intensities starting from coherent pump inputs and an initially empty output mode. For $\alpha=(\alpha_1,\ldots,\alpha_d)\in\C^d$, set
\[
|\Psi_\alpha\rangle = |0\rangle_0 \bigotimes_{j=1}^d |\alpha_j\rangle_j,
\qquad
x_j = |\alpha_j|^2 \ge 0 \quad (1\le j\le d),
\]
where each $|\alpha_j\rangle_j$ is the single-mode coherent state~\eqref{eq:coherent-state} with parameter $\alpha_j$. Define the quantum scaled output intensity
\begin{equation}\label{eq:J-hbar}
J_\hbar(t) = \|a_0 U(t)|\Psi_\alpha\rangle\|^2 = \langle\Psi_\alpha|U(t)^* a_0^\dagger a_0 U(t)|\Psi_\alpha\rangle
\end{equation}
and the classical output intensity
\begin{equation}\label{eq:J-cl}
J_{\cl}(t) = |z_0(t)|^2,
\end{equation}
where $z(t)$ solves~\eqref{eq:classical-ode} with initial data $z_0(0)=0$ and $z_j(0)=\alpha_j$ ($1\le j\le d$). Note that $J_\hbar(t)$ is finite for all $t\in\R$: expanding $|\Psi_\alpha\rangle = \bigoplus_{\mathbf{p}\in\N^d} c_{\mathbf{p}} |0;\mathbf{p}\rangle$ gives weights
\begin{equation}\label{eq:poisson-weights}
w_{\mathbf{p}} := |c_{\mathbf{p}}|^2 = \prod_{j=1}^d e^{-x_j/\hbar} \frac{(x_j/\hbar)^{p_j}}{p_j!},
\end{equation}
and since $a_0^\dagger a_0|_{\mathcal{H}_{\mathbf{p}}} = \hbar N_0|_{\mathcal{H}_{\mathbf{p}}} \le \hbar L_{\mathbf{p}} I_{\mathcal{H}_{\mathbf{p}}} \le \hbar p_1 I_{\mathcal{H}_{\mathbf{p}}}$, we have $U(t)|\Psi_\alpha\rangle\in\Dom(a_0)$ and
\begin{equation}\label{eq:J-sector-avg}
J_\hbar(t) = \sum_{\mathbf{p}\in\N^d} w_{\mathbf{p}} J_{\hbar,\mathbf{p}}(t),
\qquad
J_{\hbar,\mathbf{p}}(t) := \langle 0;\mathbf{p}| e^{it H_{\mathbf{p}}/\hbar}\,(\hbar N_0)\,e^{-it H_{\mathbf{p}}/\hbar} |0;\mathbf{p}\rangle \le \hbar p_1,
\end{equation}
with $\sum_{\mathbf{p}} w_{\mathbf{p}} \hbar p_1 = x_1 < \infty$.

For multi-indices $0\le\mathbf{k}\le\mathbf{r}$, define the combinatorial coefficients
\begin{equation}\label{eq:Cr}
C_{\mathbf{r}}(\mathbf{k}) = \prod_{j=1}^d \binom{r_j}{k_j}^{\!2} k_j!,
\qquad
x^{\boldsymbol{\ell}} = \prod_{j=1}^d x_j^{\ell_j}.
\end{equation}
We first record the elementary combinatorial and Poisson-moment identities needed for the proof.

\begin{lemma}[Falling-factorial overlap identity and Poisson moments]\label{lem:combinatorics}
For all $p,r\in\N$,
\begin{equation}\label{eq:falling-square}
(p^{\underline{r}})^2 = \sum_{k=0}^r \binom{r}{k}^{\!2} k!\,p^{\underline{2r-k}},
\qquad
p^{\underline{r}}(p-r)^{\underline{r}} = p^{\underline{2r}}.
\end{equation}
Moreover, if $P\sim\operatorname{Poisson}(\mu)$ with $\mu\ge 0$, then for every $m\in\N$,
\begin{equation}\label{eq:poisson-moment}
\E[P^{\underline{m}}] = \mu^m.
\end{equation}
\end{lemma}

\begin{proof}
The second identity in~\eqref{eq:falling-square} is immediate from the definition of the falling factorial (with both sides equal to $0$ when $p<2r$). For the first identity, interpret $p^{\underline{r}}$ as the number of injective maps from $\{1,\ldots,r\}$ into $\{1,\ldots,p\}$. Then $(p^{\underline{r}})^2$ counts all ordered pairs $(f_1,f_2)$ of such maps. Partition these pairs by the size $k=|\operatorname{im}(f_1)\cap\operatorname{im}(f_2)|\in\{0,\ldots,r\}$ of their image overlap. To construct a pair with overlap size $k$: choose the $k$-element subset of $\{1,\ldots,r\}$ mapped by $f_1$ to the overlap ($\binom{r}{k}$ ways), choose the $k$-element subset mapped by $f_2$ to the overlap ($\binom{r}{k}$ ways), choose the bijection matching those two subsets ($k!$ ways), and assign $2r-k$ distinct values from $\{1,\ldots,p\}$ to the resulting $2r-k$ distinct slots ($p^{\underline{2r-k}}$ ways, which vanishes automatically if $p<2r-k$). Summing over $k=0,\ldots,r$ yields the first identity in~\eqref{eq:falling-square}.

For~\eqref{eq:poisson-moment}, if $\mu=0$ then $P=0$ almost surely and both sides equal $\delta_{m,0}$. If $\mu>0$,
\[
\E[P^{\underline{m}}]
=
\sum_{p=m}^\infty e^{-\mu}\frac{\mu^p}{p!}\,\frac{p!}{(p-m)!}
=
\mu^m \sum_{q=0}^\infty e^{-\mu}\frac{\mu^q}{q!}
=
\mu^m. \qedhere
\]
\end{proof}

\begin{theorem}[Universal quartic quantum deficit]\label{thm:quartic-deficit}
Fix $\hbar>0$, $g\in\C$, and initial pump intensities $x=(x_1,\ldots,x_d)\in[0,\infty)^d$. Then
\begin{equation}\label{eq:deficit}
J_\hbar(t) - J_{\cl}(t)
=
-\frac{|g|^4}{3}\,D_{\mathbf{r}}(x;\hbar)\,t^4 + O(t^6)
\qquad (t\to 0),
\end{equation}
where
\begin{equation}\label{eq:Dr}
D_{\mathbf{r}}(x;\hbar)
=
\sum_{\substack{0\le\mathbf{k}\le\mathbf{r}\\ |\mathbf{k}|\ge 2}}
C_{\mathbf{r}}(\mathbf{k})\,\hbar^{|\mathbf{k}|-1}\,x^{2\mathbf{r}-\mathbf{k}}.
\end{equation}
More precisely, there exist polynomials $Q_{\mathrm{q}}(x;\hbar,|g|)$ and $Q_{\cl}(x;|g|)$ in $x_1,\ldots,x_d$ (with nonnegative coefficients, depending only on $\mathbf{r}$, $\hbar$, and $|g|$) such that for all $t\in\R$,
\begin{equation}\label{eq:global-remainder}
\left|
\bigl(J_\hbar(t)-J_{\cl}(t)\bigr) + \frac{|g|^4}{3}\,D_{\mathbf{r}}(x;\hbar)\,t^4
\right|
\le
\bigl(Q_{\mathrm{q}}(x;\hbar,|g|) + Q_{\cl}(x;|g|)\bigr)\,t^6.
\end{equation}
In particular, whenever $R=\sum_{j=1}^d r_j \ge 2$, all $x_j>0$, and $g\neq 0$, we have $D_{\mathbf{r}}(x;\hbar)>0$, and hence
\[
J_\hbar(t) < J_{\cl}(t)
\]
for all sufficiently small nonzero $t$.
\end{theorem}

\begin{proof}
We establish the quantum expansion, the classical expansion, and their uniform-in-$t$ sixth-order remainder bounds in four steps.

\medskip
\noindent\textbf{Step 1: Charge-sector expansion and evenness.}
Fix $\mathbf{p}\in\N^d$ and write $M_{\mathbf{p}} := H_{\mathbf{p}}/\hbar$ and $A_{\mathbf{p}} := \hbar N_0|_{\mathcal{H}_{\mathbf{p}}}$, so that $J_{\hbar,\mathbf{p}}(t) = \langle 0;\mathbf{p}| e^{it M_{\mathbf{p}}} A_{\mathbf{p}} e^{-it M_{\mathbf{p}}} |0;\mathbf{p}\rangle$. First observe that $J_{\hbar,\mathbf{p}}(t)$ is an even entire function of $t$. Indeed, the unitary output-phase reflection $V_{\mathbf{p}} := (-1)^{N_0}|_{\mathcal{H}_{\mathbf{p}}}$ satisfies $V_{\mathbf{p}}|k;\mathbf{p}\rangle = (-1)^k|k;\mathbf{p}\rangle$, hence $V_{\mathbf{p}} X_{\mathbf{r}} V_{\mathbf{p}}^* = -X_{\mathbf{r}}$ and $V_{\mathbf{p}} M_{\mathbf{p}} V_{\mathbf{p}}^* = -M_{\mathbf{p}}$, while $V_{\mathbf{p}} A_{\mathbf{p}} V_{\mathbf{p}}^* = A_{\mathbf{p}}$ and $V_{\mathbf{p}}|0;\mathbf{p}\rangle = |0;\mathbf{p}\rangle$. Therefore $V_{\mathbf{p}} e^{-it M_{\mathbf{p}}} V_{\mathbf{p}}^* = e^{it M_{\mathbf{p}}}$, which gives $J_{\hbar,\mathbf{p}}(-t) = J_{\hbar,\mathbf{p}}(t)$ for all $t\in\R$. In particular, all odd derivatives of $J_{\hbar,\mathbf{p}}$ vanish at $t=0$.

Define
\[
F_{\mathbf{p}} := \prod_{j=1}^d p_j^{\underline{r_j}},
\qquad
B_{\mathbf{p}} := \prod_{j=1}^d (p_j - r_j)^{\underline{r_j}}.
\]
By~\eqref{eq:bk}, the first two squared shift weights are $b_0^2 = F_{\mathbf{p}}$ and $b_1^2 = 2 B_{\mathbf{p}}$. Let $s := \hbar^{(R-1)/2}$, so the off-diagonal entries of $M_{\mathbf{p}}$ are $g s b_k$ and $\overline{g} s b_k$. We compute the Taylor coefficients of $J_{\hbar,\mathbf{p}}(t)$ through $t^4$, checking all three cases for $L_{\mathbf{p}}$:
\begin{itemize}
\item If $L_{\mathbf{p}}=0$ (inactive sector), then $\dim\mathcal{H}_{\mathbf{p}}=1$, $M_{\mathbf{p}}=0$, and $J_{\hbar,\mathbf{p}}(t)\equiv 0$. Since $p_j < r_j$ for some $j$, we also have $F_{\mathbf{p}}=0$.
\item If $L_{\mathbf{p}}=1$ (two-level sector), then $p_j - r_j < r_j$ for some $j$, so $b_1 = B_{\mathbf{p}} = 0$, and $M_{\mathbf{p}}$ is a $2\times 2$ matrix with off-diagonal $g s b_0$. Thus
\[
J_{\hbar,\mathbf{p}}(t)
=
\hbar \sin^2(|g| s b_0 t)
=
\hbar |g|^2 s^2 b_0^2 t^2 - \frac{1}{3}\hbar |g|^4 s^4 b_0^4 t^4 + O_{\mathbf{p}}(t^6).
\]
Since $\hbar s^2 = \hbar^R$, $\hbar s^4 = \hbar^{2R-1}$, $b_0^2 = F_{\mathbf{p}}$, and $B_{\mathbf{p}}=0$, this agrees with~\eqref{eq:sector-taylor} below.
\item If $L_{\mathbf{p}}\ge 2$, expand $|\psi_{\mathbf{p}}(t)\rangle = e^{-it M_{\mathbf{p}}}|0;\mathbf{p}\rangle = \sum_{k=0}^{L_{\mathbf{p}}} c_k(t)|k;\mathbf{p}\rangle$. Because $M_{\mathbf{p}}$ changes $k$ by $\pm 1$, we have $c_k(t) = O_{\mathbf{p}}(t^k)$, so $|c_k(t)|^2 = O_{\mathbf{p}}(t^6)$ for all $k\ge 3$. Computing $M_{\mathbf{p}}^m|0;\mathbf{p}\rangle$ for $m=1,2,3$ directly from~\eqref{eq:weighted-shift}:
\begin{align*}
M_{\mathbf{p}}|0;\mathbf{p}\rangle &= g s b_0 |1;\mathbf{p}\rangle, \\
M_{\mathbf{p}}^2|0;\mathbf{p}\rangle &= |g|^2 s^2 b_0^2 |0;\mathbf{p}\rangle + g^2 s^2 b_0 b_1 |2;\mathbf{p}\rangle, \\
M_{\mathbf{p}}^3|0;\mathbf{p}\rangle &= g |g|^2 s^3 b_0(b_0^2 + b_1^2)|1;\mathbf{p}\rangle + g^3 s^3 b_0 b_1 b_2 |3;\mathbf{p}\rangle
\end{align*}
(with the last term absent if $L_{\mathbf{p}}=2$). Therefore
\begin{align*}
c_1(t) &= -it g s b_0 + \frac{it^3}{6} g|g|^2 s^3 b_0(b_0^2+b_1^2) + O_{\mathbf{p}}(t^5), \\
c_2(t) &= -\frac{t^2}{2} g^2 s^2 b_0 b_1 + O_{\mathbf{p}}(t^4).
\end{align*}
Taking squared moduli gives
\begin{align*}
|c_1(t)|^2 &= |g|^2 s^2 b_0^2 t^2 - \frac{1}{3}|g|^4 s^4 b_0^2(b_0^2+b_1^2)t^4 + O_{\mathbf{p}}(t^6), \\
|c_2(t)|^2 &= \frac{1}{4}|g|^4 s^4 b_0^2 b_1^2 t^4 + O_{\mathbf{p}}(t^6).
\end{align*}
Hence $J_{\hbar,\mathbf{p}}(t) = \hbar\bigl(|c_1(t)|^2 + 2|c_2(t)|^2\bigr) + O_{\mathbf{p}}(t^6)$ has $t^4$ coefficient
\[
\hbar |g|^4 s^4 b_0^2 \left(-\frac{1}{3}b_0^2 - \frac{1}{3}b_1^2 + \frac{1}{2}b_1^2\right)
=
\frac{\hbar^{2R-1}|g|^4}{3} b_0^2\left(\frac{1}{2}b_1^2 - b_0^2\right)
=
\frac{\hbar^{2R-1}|g|^4}{3} F_{\mathbf{p}}(B_{\mathbf{p}}-F_{\mathbf{p}}).
\]
\end{itemize}
In all three cases ($L_{\mathbf{p}}\ge 0$), the Taylor polynomial of $J_{\hbar,\mathbf{p}}(t)$ through order $5$ is
\begin{equation}\label{eq:sector-taylor}
T_{\hbar,\mathbf{p}}(t)
=
\hbar^R |g|^2 F_{\mathbf{p}} t^2
+
\frac{\hbar^{2R-1}|g|^4}{3} F_{\mathbf{p}}(B_{\mathbf{p}}-F_{\mathbf{p}}) t^4.
\end{equation}

\medskip
\noindent\textbf{Step 2: Uniform-in-time sector remainder bound and Poisson averaging.}
For every $s\in\R$, differentiating $J_{\hbar,\mathbf{p}}(s) = \langle 0;\mathbf{p}| e^{is M_{\mathbf{p}}} A_{\mathbf{p}} e^{-is M_{\mathbf{p}}} |0;\mathbf{p}\rangle$ six times yields
\[
J_{\hbar,\mathbf{p}}^{(6)}(s)
=
\langle 0;\mathbf{p}| e^{is M_{\mathbf{p}}} \bigl(\ad_{i M_{\mathbf{p}}}^6(A_{\mathbf{p}})\bigr) e^{-is M_{\mathbf{p}}} |0;\mathbf{p}\rangle.
\]
Since $e^{-is M_{\mathbf{p}}}$ is unitary and $\|\ad_{i M_{\mathbf{p}}}(Y)\|_{\op} \le 2\|M_{\mathbf{p}}\|_{\op}\|Y\|_{\op}$, we obtain the global bound
\[
\sup_{s\in\R} \bigl|J_{\hbar,\mathbf{p}}^{(6)}(s)\bigr|
\le
\bigl(2\|M_{\mathbf{p}}\|_{\op}\bigr)^6 \|A_{\mathbf{p}}\|_{\op}.
\]
Now $\|A_{\mathbf{p}}\|_{\op} = \hbar L_{\mathbf{p}} \le \hbar p_1$. Moreover, $M_{\mathbf{p}} = g\hbar^{-1}X_{\mathbf{r}}|_{\mathcal{H}_{\mathbf{p}}} + \overline{g}\hbar^{-1}X_{\mathbf{r}}^\dagger|_{\mathcal{H}_{\mathbf{p}}}$ is the sum of a weighted shift and its adjoint, so by the triangle inequality
\[
\|M_{\mathbf{p}}\|_{\op}
\le
2|g|\hbar^{(R-1)/2} \max_{0\le k < L_{\mathbf{p}}} b_k
\le
2|g|\hbar^{(R-1)/2} \sqrt{(p_1+1)\prod_{j=1}^d p_j^{r_j}}.
\]
Consequently, Taylor's theorem with Lagrange remainder at $t=0$ gives, for every $\mathbf{p}\in\N^d$ and all $t\in\R$,
\begin{equation}\label{eq:sector-rem}
\bigl|J_{\hbar,\mathbf{p}}(t) - T_{\hbar,\mathbf{p}}(t)\bigr|
\le
\frac{t^6}{6!}\,\bigl(2\|M_{\mathbf{p}}\|_{\op}\bigr)^6 \|A_{\mathbf{p}}\|_{\op}
\le
\frac{4^6 |g|^6 \hbar^{3R-2}}{6!}\,p_1(p_1+1)^3 \left(\prod_{j=1}^d p_j^{3r_j}\right) t^6.
\end{equation}

We now average~\eqref{eq:sector-taylor} and~\eqref{eq:sector-rem} over the independent Poisson variables $P_j\sim\operatorname{Poisson}(\mu_j)$ with $\mu_j=x_j/\hbar$ from~\eqref{eq:poisson-weights}--\eqref{eq:J-sector-avg}. Since every polynomial in $(P_1,\ldots,P_d)$ has expectation equal to a polynomial in $(\mu_1,\ldots,\mu_d)$ with nonnegative coefficients (each monomial $P_j^m$ is a nonnegative integer combination of falling factorials $P_j^{\underline{\ell}}$, whose expectations are $\mu_j^\ell$ by Lemma~\ref{lem:combinatorics}), averaging~\eqref{eq:sector-rem} yields a polynomial $Q_{\mathrm{q}}(x;\hbar,|g|)$ in $x$ with nonnegative coefficients such that
\[
\bigl|J_\hbar(t) - \E[T_{\hbar,\mathbf{P}}(t)]\bigr| \le Q_{\mathrm{q}}(x;\hbar,|g|)\,t^6 \qquad \text{for all } t\in\R.
\]
To evaluate $\E[T_{\hbar,\mathbf{P}}(t)]$, Lemma~\ref{lem:combinatorics} and independence of $P_1,\ldots,P_d$ give
\begin{align*}
\E[F_{\mathbf{P}}] &= \prod_{j=1}^d \E[P_j^{\underline{r_j}}] = \mu^{\mathbf{r}} = \hbar^{-R} x^{\mathbf{r}}, \\
\E[F_{\mathbf{P}} B_{\mathbf{P}}] &= \prod_{j=1}^d \E[P_j^{\underline{2r_j}}] = \mu^{2\mathbf{r}} = \hbar^{-2R} x^{2\mathbf{r}} = \bigl(\E[F_{\mathbf{P}}]\bigr)^2, \\
\E[F_{\mathbf{P}}^2] &= \prod_{j=1}^d \sum_{k_j=0}^{r_j} \binom{r_j}{k_j}^{\!2} k_j!\,\E[P_j^{\underline{2r_j-k_j}}]
= \sum_{0\le\mathbf{k}\le\mathbf{r}} C_{\mathbf{r}}(\mathbf{k})\,\mu^{2\mathbf{r}-\mathbf{k}}.
\end{align*}
Notice that the $\mathbf{k}=0$ term of $\E[F_{\mathbf{P}}^2]$ is $C_{\mathbf{r}}(0)\mu^{2\mathbf{r}}=\mu^{2\mathbf{r}}$, which cancels $\E[F_{\mathbf{P}} B_{\mathbf{P}}]$ identically! Thus
\begin{equation}\label{eq:variance-identity}
\E\bigl[F_{\mathbf{P}}(B_{\mathbf{P}}-F_{\mathbf{P}})\bigr]
=
-\Var(F_{\mathbf{P}})
=
-\sum_{\substack{0\le\mathbf{k}\le\mathbf{r}\\ |\mathbf{k}|\ge 1}}
C_{\mathbf{r}}(\mathbf{k})\,\hbar^{|\mathbf{k}|-2R}\,x^{2\mathbf{r}-\mathbf{k}}.
\end{equation}
Substituting into $\E[T_{\hbar,\mathbf{P}}(t)]$ gives the exact quantum expansion
\begin{equation}\label{eq:J-hbar-exp}
J_\hbar(t)
=
|g|^2 x^{\mathbf{r}} t^2
-
\frac{|g|^4}{3}
\sum_{\substack{0\le\mathbf{k}\le\mathbf{r}\\ |\mathbf{k}|\ge 1}}
C_{\mathbf{r}}(\mathbf{k})\,\hbar^{|\mathbf{k}|-1}\,x^{2\mathbf{r}-\mathbf{k}} t^4
+
R_{\mathrm{q}}(t),
\qquad
|R_{\mathrm{q}}(t)| \le Q_{\mathrm{q}}(x;\hbar,|g|)\,t^6.
\end{equation}

\medskip
\noindent\textbf{Step 3: Classical expansion, evenness, and global remainder bound.}
Consider the classical solution $z(t)$ of~\eqref{eq:classical-ode} with $z_0(0)=0$ and $z_j(0)=\alpha_j$ ($1\le j\le d$). First, $J_{\cl}(t)=|z_0(t)|^2$ is even in $t$: defining $\tilde{z}_0(t) := -z_0(-t)$ and $\tilde{z}_j(t) := z_j(-t)$ ($1\le j\le d$), a direct substitution into~\eqref{eq:classical-ode} shows that $\tilde{z}(t)$ solves the same ODE system with the same initial data $\tilde{z}_0(0)=0$ and $\tilde{z}_j(0)=\alpha_j$. By uniqueness of solutions, $\tilde{z}(t)=z(t)$, so $z_0(-t)=-z_0(t)$ and $J_{\cl}(-t)=J_{\cl}(t)$ for all $t\in\R$.

Next, set $w(t) := g\bar{z}_0(t)\prod_{j=1}^d z_j(t)^{r_j}$. From~\eqref{eq:classical-H} and~\eqref{eq:classical-ode},
\[
h = w + \bar{w} = 2\operatorname{Re} w,
\qquad
\dot{J}_{\cl} = \dot{z}_0\bar{z}_0 + z_0\dot{\bar{z}}_0 = -iw + i\bar{w} = 2\operatorname{Im} w.
\]
Hence $h^2 + \dot{J}_{\cl}^2 = 4|w|^2 = 4|g|^2 J_{\cl}\prod_{j=1}^d |z_j|^{2r_j}$. Because $h\equiv h(z(0))=0$ and $|z_j(t)|^2 = x_j - r_j J_{\cl}(t)$ by~\eqref{eq:classical-mr}, the classical output intensity satisfies the first integral
\begin{equation}\label{eq:classical-first-int}
\dot{J}_{\cl}^2 = 4|g|^2 P(J_{\cl}),
\qquad
P(J) := J \prod_{j=1}^d (x_j - r_j J)^{r_j}.
\end{equation}
Computing $\ddot{J}_{\cl} = \{\{|z_0|^2,h\},h\}$ directly from~\eqref{eq:poisson}--\eqref{eq:classical-ode} (valid for all $t\in\R$, with no need to divide by $\dot{J}_{\cl}$) yields
\begin{equation}\label{eq:classical-second}
\ddot{J}_{\cl}
=
2|g|^2 \prod_{j=1}^d |z_j|^{2r_j}
-
2|g|^2 |z_0|^2 \sum_{j=1}^d r_j^2 |z_j|^{2(r_j-1)} \prod_{m\neq j} |z_m|^{2r_m}
=
2|g|^2 P'(J_{\cl}).
\end{equation}
Expanding $P(J) = x^{\mathbf{r}} J - \left(\sum_{j=1}^d r_j^2 x^{\mathbf{r}-e_j}\right) J^2 + O(J^3)$ gives
\[
P'(0) = x^{\mathbf{r}},
\qquad
P''(0) = -2\sum_{j=1}^d r_j^2 x^{\mathbf{r}-e_j}.
\]
Since $J_{\cl}(0)=\dot{J}_{\cl}(0)=0$, evaluating~\eqref{eq:classical-second} and its second derivative
\begin{equation}\label{eq:Jcl-4th}
J_{\cl}^{(4)}
=
2|g|^2\bigl(P'''(J_{\cl})\dot{J}_{\cl}^2 + P''(J_{\cl})\ddot{J}_{\cl}\bigr)
=
4|g|^4\bigl(2 P'''(J_{\cl})P(J_{\cl}) + P''(J_{\cl})P'(J_{\cl})\bigr)
\end{equation}
at $t=0$ gives $\ddot{J}_{\cl}(0)=2|g|^2 x^{\mathbf{r}}$ and $J_{\cl}^{(4)}(0) = 4|g|^4 P''(0)P'(0) = -8|g|^4 \sum_{j=1}^d r_j^2 x^{2\mathbf{r}-e_j}$.

Furthermore, writing $G_4(J) := 4|g|^4\bigl(2P'''(J)P(J) + P''(J)P'(J)\bigr)$ in~\eqref{eq:Jcl-4th} and differentiating twice more using~\eqref{eq:classical-first-int}--\eqref{eq:classical-second} shows that
\[
J_{\cl}^{(6)}(s) = 4|g|^2 G_4''(J_{\cl}(s))P(J_{\cl}(s)) + 2|g|^2 G_4'(J_{\cl}(s))P'(J_{\cl}(s))
\]
is a fixed polynomial in $|g|^2$, $x_1,\ldots,x_d$, and $J_{\cl}(s)$. Because $0\le J_{\cl}(s)\le x_1$ for all $s\in\R$ (by~\eqref{eq:classical-mr} and $r_1\ge 1$), replacing each monomial in $J_{\cl}(s)$ by the corresponding power of $x_1$ bounds $\sup_{s\in\R}|J_{\cl}^{(6)}(s)|/6!$ by a polynomial $Q_{\cl}(x;|g|)$ in $x$ with nonnegative coefficients. Since $J_{\cl}$ is even, Taylor's theorem gives
\begin{equation}\label{eq:J-cl-exp}
J_{\cl}(t)
=
|g|^2 x^{\mathbf{r}} t^2
-
\frac{|g|^4}{3} \sum_{j=1}^d r_j^2 x^{2\mathbf{r}-e_j} t^4
+
R_{\cl}(t),
\qquad
|R_{\cl}(t)| \le Q_{\cl}(x;|g|)\,t^6
\end{equation}
for all $t\in\R$.

\medskip
\noindent\textbf{Step 4: Subtraction and strict positivity.}
For $|\mathbf{k}|=1$, we have $\mathbf{k}=e_j$ for some $1\le j\le d$, so $C_{\mathbf{r}}(e_j) = \binom{r_j}{1}^2 1! = r_j^2$ and $\hbar^{|\mathbf{k}|-1}=\hbar^0=1$. Thus the fourth-order terms in~\eqref{eq:J-cl-exp} coincide \emph{precisely} with the $|\mathbf{k}|=1$ terms in~\eqref{eq:J-hbar-exp}. Subtracting~\eqref{eq:J-cl-exp} from~\eqref{eq:J-hbar-exp} proves~\eqref{eq:deficit}--\eqref{eq:global-remainder}.

Finally, every coefficient $C_{\mathbf{r}}(\mathbf{k})\hbar^{|\mathbf{k}|-1}$ in~\eqref{eq:Dr} is strictly positive. If $R=\sum_{j=1}^d r_j \ge 2$, the index set $\{0\le\mathbf{k}\le\mathbf{r}: |\mathbf{k}|\ge 2\}$ is nonempty (for instance, it contains $\mathbf{k}=\mathbf{r}$). Hence when all $x_j>0$ and $g\neq 0$, we have $D_{\mathbf{r}}(x;\hbar)>0$, so $J_\hbar(t) < J_{\cl}(t)$ for all sufficiently small nonzero $t$.
\end{proof}

\begin{remark}[The linear threshold $R=1$]
When $d=1$ and $r_1=1$, the interaction $H = g a_0^\dagger a_1 + \overline{g} a_0 a_1^\dagger$ describes linear frequency translation (a beam splitter). The sum defining $D_{(1)}(x;\hbar)$ is empty ($D_{(1)}\equiv 0$), and in fact $a_0(t) = \cos(|g|t)\,a_0 - i\frac{g}{|g|}\sin(|g|t)\,a_1$, giving $J_\hbar(t) = x_1\sin^2(|g|t) = J_{\cl}(t)$ identically for all $t\in\R$. The quartic deficit is thus a strictly \emph{nonlinear} ($R\ge 2$) quantum phenomenon.
\end{remark}

\section{Phenomenology of the quartic deficit}\label{sec:phenomenology}

Theorem~\ref{thm:quartic-deficit} provides an explicit algebraic formula, but its physical meaning becomes transparent when examined from two complementary perspectives: operator dynamics in the Heisenberg picture and discrete photon counting in Fock space.

\subsection*{Spontaneous multi-photon back-conversion in the Heisenberg picture}

Let $A_{\mathbf{r}} = \prod_{j=1}^d a_j^{r_j}$ be the pump annihilation monomial from~\eqref{eq:hamiltonian}, so $X_{\mathbf{r}}=a_0^\dagger A_{\mathbf{r}}$. Computing the first two Heisenberg time derivatives of the output intensity $a_0^\dagger a_0$ directly from~\eqref{eq:ccr} gives
\[
\frac{i}{\hbar}[H, a_0^\dagger a_0] = -i\bigl(g X_{\mathbf{r}} - \overline{g} X_{\mathbf{r}}^\dagger\bigr),
\]
and hence the exact operator acceleration law
\begin{equation}\label{eq:heisenberg-accel}
\left(\frac{i}{\hbar}\right)^2 [H, [H, a_0^\dagger a_0]]
=
\frac{2|g|^2}{\hbar}[X_{\mathbf{r}}^\dagger, X_{\mathbf{r}}]
=
2|g|^2 A_{\mathbf{r}}^\dagger A_{\mathbf{r}}
-
\frac{2|g|^2}{\hbar}\,(a_0^\dagger a_0)\,[A_{\mathbf{r}}, A_{\mathbf{r}}^\dagger],
\end{equation}
where we used $X_{\mathbf{r}}^\dagger X_{\mathbf{r}} = (a_0^\dagger a_0 + \hbar) A_{\mathbf{r}}^\dagger A_{\mathbf{r}}$ and $X_{\mathbf{r}} X_{\mathbf{r}}^\dagger = (a_0^\dagger a_0) A_{\mathbf{r}} A_{\mathbf{r}}^\dagger$.

Every qualitative feature of Theorem~\ref{thm:quartic-deficit} is visible in~\eqref{eq:heisenberg-accel}:
\begin{enumerate}
\item \textbf{Exact $O(t^2)$ agreement.} The upward driving term $2|g|^2 A_{\mathbf{r}}^\dagger A_{\mathbf{r}}$ is already normal-ordered, so its coherent-state expectation equals $2|g|^2 x^{\mathbf{r}}$ with zero commutator correction. Because the output starts empty ($a_0|\Psi_\alpha\rangle=0$), the second term vanishes at $t=0$. Thus initial up-conversion proceeds at the exact classical rate: $\ddot{J}_\hbar(0)=\ddot{J}_{\cl}(0)=2|g|^2 x^{\mathbf{r}}$.
\item \textbf{Enhanced restoring force at $O(t^4)$.} Only \emph{after} output photons have been generated ($a_0^\dagger a_0 \sim t^2$) does the back-conversion restoring term $-\frac{2|g|^2}{\hbar}(a_0^\dagger a_0)[A_{\mathbf{r}}, A_{\mathbf{r}}^\dagger]$ activate. By Proposition~\ref{prop:wick}, the Wick symbol of the restoring coefficient $\frac{1}{\hbar}[A_{\mathbf{r}}, A_{\mathbf{r}}^\dagger]$ is
\begin{equation}\label{eq:commutator-wick}
\sigma_\hbar\!\left(\frac{1}{\hbar}[A_{\mathbf{r}}, A_{\mathbf{r}}^\dagger]\right)(z,\bar{z})
=
\frac{1}{\hbar}\bigl(z^{\mathbf{r}}\star_\hbar \bar{z}^{\mathbf{r}} - |z|^{2\mathbf{r}}\bigr)
=
\underbrace{\sum_{j=1}^d r_j^2 |z|^{2(\mathbf{r}-e_j)}}_{\substack{i\{z^{\mathbf{r}},\bar{z}^{\mathbf{r}}\}\\ \text{(classical depletion)}}}
\;+\;
\underbrace{\sum_{\substack{0\le\mathbf{k}\le\mathbf{r}\\ |\mathbf{k}|\ge 2}} C_{\mathbf{r}}(\mathbf{k})\,\hbar^{|\mathbf{k}|-1}\,|z|^{2(\mathbf{r}-\mathbf{k})}}_{\substack{\widetilde{D}_{\mathbf{r}}(|z|^2;\hbar)\\ \text{(spontaneous back-conversion)}}},
\end{equation}
where $D_{\mathbf{r}}(x;\hbar) = x^{\mathbf{r}}\,\widetilde{D}_{\mathbf{r}}(x;\hbar)$.
\end{enumerate}

The index $|\mathbf{k}|$ counts how many pump creation and annihilation operators contract against the vacuum when normal-ordering $A_{\mathbf{r}}A_{\mathbf{r}}^\dagger$. Physically, when an output photon reconverts into $R$ pump photons, each factor $a_j a_j^\dagger = a_j^\dagger a_j + \hbar$ splits into a stimulated part ($a_j^\dagger a_j$) and a spontaneous vacuum part ($\hbar$).
\begin{itemize}
\item The \textbf{single-contraction terms} ($|\mathbf{k}|=1$) carry a single power of $\hbar$, which cancels the $1/\hbar$ prefactor in Heisenberg's equation; they survive the $\hbar\to 0$ limit as the classical Poisson bracket $i\{z^{\mathbf{r}},\bar{z}^{\mathbf{r}}\}$, reproducing classical stimulated back-conversion and pump depletion in~\eqref{eq:classical-second}.
\item The \textbf{multi-contraction terms} ($|\mathbf{k}|\ge 2$) carry positive powers $\hbar^{|\mathbf{k}|-1}$ and represent \textbf{simultaneous spontaneous (vacuum-seeded) down-conversion} of the newly created output photon back into the pump modes--ranging from partially spontaneous processes ($|\mathbf{k}|=2$) up to fully spontaneous $R$-photon parametric down-conversion into the vacuum ($|\mathbf{k}|=R$, contributing $\mathbf{r}!\,\hbar^{R-1}$).
\end{itemize}
Because every contraction coefficient in~\eqref{eq:commutator-wick} is strictly positive, vacuum fluctuations in the pump modes \emph{always} stiffen the restoring force pulling energy back out of mode $0$. When $g\neq 0$ and all $x_j>0$, dividing~\eqref{eq:deficit} by the leading conversion signal $|g|^2 x^{\mathbf{r}} t^2$ expresses the fractional quantum deficit directly in terms of $\widetilde{D}_{\mathbf{r}}$:
\begin{equation}\label{eq:fractional-deficit}
\frac{J_\hbar(t)-J_{\cl}(t)}{|g|^2 x^{\mathbf{r}} t^2}
=
-\frac{|g|^2}{3}\,\widetilde{D}_{\mathbf{r}}(x;\hbar)\,t^2 + O(t^4)
=
-\frac{|g|^2}{3}\left[
\sigma_\hbar\!\left(\frac{1}{\hbar}[A_{\mathbf{r}},A_{\mathbf{r}}^\dagger]\right)
-
i\{z^{\mathbf{r}},\bar{z}^{\mathbf{r}}\}
\right]_{|z_j|^2=x_j} t^2 + O(t^4).
\end{equation}

\subsection*{Discrete photon depletion and variance in Fock space}

In the Fock-sector proof of Theorem~\ref{thm:quartic-deficit}, the same deficit appears in a complementary guise. Within a fixed charge sector $\mathcal{H}_{\mathbf{p}}$, the $t^4$ coefficient~\eqref{eq:sector-taylor} is proportional to $F_{\mathbf{p}}(B_{\mathbf{p}}-F_{\mathbf{p}})\le 0$, reflecting the competition between two second-step transitions out of the one-photon state $|1;\mathbf{p}\rangle$:
\begin{itemize}
\item Stepping \emph{upward} to $|2;\mathbf{p}\rangle$ must remove a second batch of $\mathbf{r}$ photons from an \emph{already-depleted} pump containing $p_j-r_j$ photons, giving rate factor $B_{\mathbf{p}}=\prod_j(p_j-r_j)^{\underline{r_j}}$ (which vanishes outright in two-level sectors $L_{\mathbf{p}}=1$, where discrete photon exhaustion blocks $|2;\mathbf{p}\rangle$ completely).
\item Stepping \emph{downward} back to $|0;\mathbf{p}\rangle$ creates $\mathbf{r}$ photons into the pump and enjoys bosonic enhancement back up to $p_j$, giving the larger rate factor $F_{\mathbf{p}}=\prod_j p_j^{\underline{r_j}}\ge B_{\mathbf{p}}$.
\end{itemize}
Averaging over the Poisson photon statistics of coherent pumps turns $\E[F_{\mathbf{P}}(B_{\mathbf{P}}-F_{\mathbf{P}})]$ into $-\Var(F_{\mathbf{P}})$ in~\eqref{eq:variance-identity}. The $|\mathbf{k}|=1$ part of $\Var(F_{\mathbf{P}})$ matches the linearized (delta-method) Poisson variance $\sum_j (\partial_{\mu_j}\mu^{\mathbf{r}})^2 \Var(P_j) = \sum_j r_j^2 \mu^{2\mathbf{r}-e_j}$, which is classical pump depletion; the $|\mathbf{k}|\ge 2$ remainder $D_{\mathbf{r}}(x;\hbar)$ is precisely the non-Gaussian, multiphoton excess of $\Var(F_{\mathbf{P}})$.

\subsection*{Three optical examples and scaling regimes}

Write $\bar{n}_j = x_j/\hbar$ for the mean initial photon number in pump mode $j$.

\medskip
\noindent\textbf{1. Sum-frequency generation, $\mathbf{r}=(1,1)$.}
Writing $x=|\alpha_1|^2$ and $y=|\alpha_2|^2$, Theorem~\ref{thm:quartic-deficit} gives
\[
J_\hbar(t) = |g|^2 xy\,t^2 - \frac{|g|^4}{3}xy(x+y+\hbar)\,t^4 + O(t^6),
\qquad
J_{\cl}(t) = |g|^2 xy\,t^2 - \frac{|g|^4}{3}xy(x+y)\,t^4 + O(t^6),
\]
and therefore
\begin{equation}\label{eq:sfg-deficit}
\boxed{
J_\hbar(t) - J_{\cl}(t) = -\frac{\hbar|g|^4}{3}\,xy\,t^4 + O(t^6).
}
\end{equation}
Here $\sigma_\hbar(\hbar^{-1}[a_1 a_2, a_1^\dagger a_2^\dagger]) = x+y+\hbar$: the $+\hbar$ term is spontaneous parametric down-conversion (SPDC) of an output photon into a signal--idler pair. The ratio of the quantum deficit to the classical $t^4$ pump-depletion term is
\[
\frac{\text{quantum deficit}}{\text{classical depletion}} = \frac{\hbar}{x+y} = \frac{1}{\bar{n}_1+\bar{n}_2}.
\]
Three regimes stand out immediately:
\begin{itemize}
\item \emph{Macroscopic pumps ($\bar{n}_1+\bar{n}_2\gg 1$):} the deficit is suppressed by $O\bigl((\bar{n}_1+\bar{n}_2)^{-1}\bigr)$ relative to classical depletion, quantifying convergence to the coupled-mode equations.
\item \emph{Undepleted-pump limit ($\bar{n}_1\gg 1$, $\bar{n}_2\sim 1$):} even when mode $2$ is at the single-photon level, the relative deficit remains small ($\approx 1/\bar{n}_1$), because fixing the bright pump mode $1$ reduces $H$ to an effective linear beam splitter ($R_{\mathrm{eff}}=1$) between modes $2$ and $0$. Both pump modes must be weak for SPDC back-conversion to rival classical depletion.
\item \emph{Few-photon regime ($\bar{n}_1,\bar{n}_2\lesssim 1$):} the quantum deficit matches or exceeds classical pump depletion (at $\bar{n}_1=\bar{n}_2=\tfrac{1}{2}$, it doubles the $t^4$ turnover), making the effect directly relevant to trapped-ion simulations of the trilinear Hamiltonian~\cite{Ding2018}, cavity or circuit QED converters, and mesoscopic nanophotonic platforms operating beyond the undepleted-pump approximation~\cite{XingRalph2023,Yanagimoto2023}.
\end{itemize}

\medskip
\noindent\textbf{2. Second-harmonic generation, $\mathbf{r}=(2)$.}
With $H = g a_0^\dagger a_1^2 + \overline{g} a_0 (a_1^\dagger)^2$ and $x=|\alpha_1|^2$ (cf.\ short-time perturbative and elementary-process treatments in~\cite{KozierowskiTanas1977,Chesi2023}), Theorem~\ref{thm:quartic-deficit} gives
\[
J_\hbar(t) = |g|^2 x^2 t^2 - \frac{|g|^4}{3}(4x^3 + 2\hbar x^2)\,t^4 + O(t^6),
\]
so that
\begin{equation}\label{eq:shg-deficit}
\boxed{
J_\hbar(t) - J_{\cl}(t) = -\frac{2\hbar|g|^4}{3}\,x^2 t^4 + O(t^6).
}
\end{equation}
Comparing~\eqref{eq:shg-deficit} with~\eqref{eq:sfg-deficit} at $x=y$ reveals an extra factor of $2$: SHG is \emph{not} obtained merely by identifying the two input amplitudes in the three-mode SFG formula. The factor of $2=2!$ is a bosonic indistinguishability enhancement in $\hbar^{-1}[a_1^2,(a_1^\dagger)^2] = 4 a_1^\dagger a_1 + 2\hbar$: spontaneous down-conversion of a second-harmonic photon creates two identical photons into the \emph{same} fundamental mode. Relative to classical pump depletion, the quantum deficit has ratio $2\hbar x^2/(4x^3) = 1/(2\bar{n}_1)$. Note also that for both SFG and SHG, the fractional deficit~\eqref{eq:fractional-deficit} is completely independent of the pump intensities: $-\frac{\hbar|g|^2}{3}t^2$ for SFG and $-\frac{2\hbar|g|^2}{3}t^2$ for SHG.

\medskip
\noindent\textbf{3. Third-harmonic generation, $\mathbf{r}=(3)$.}
For $R\ge 3$, the deficit polynomial $D_{\mathbf{r}}(x;\hbar)$ exhibits multiple orders in $\hbar$. For $\mathbf{r}=(3)$,
\[
D_{(3)}(x;\hbar) = 18\hbar x^4 + 6\hbar^2 x^3,
\qquad
J_\hbar(t) - J_{\cl}(t) = -|g|^4\bigl(6\hbar x^4 + 2\hbar^2 x^3\bigr)\,t^4 + O(t^6).
\]
Here $18\hbar x^4$ arises from partially spontaneous back-conversion ($|\mathbf{k}|=2$: two spontaneous and one stimulated fundamental photon, with $C_{(3)}(2)=\binom{3}{2}^2 2!=18$), while $6\hbar^2 x^3$ arises from purely spontaneous three-photon down-conversion into the vacuum ($|\mathbf{k}|=3$, with $C_{(3)}(3)=3!=6$). For bright pumps ($\bar{n}_1\gg 1$) the $O(\hbar)$ partially spontaneous channel dominates; for $\bar{n}_1 < 1/3$ the $O(\hbar^2)$ purely spontaneous channel dominates.

\subsection*{Robustness to classical pump fluctuations and thermal light}

The global-in-time polynomial remainder bound~\eqref{eq:global-remainder} in Theorem~\ref{thm:quartic-deficit} implies that the quartic deficit cannot be washed out by classical pump noise, amplitude fluctuations, or inter-mode intensity correlations--even for unbounded classical distributions such as thermal light.

\begin{corollary}[Classical mixtures of coherent inputs]\label{cor:mixtures}
Let $\rho_{\mathrm{in}} = \int_{\C^d} |\Psi_\alpha\rangle\langle\Psi_\alpha|\,d\nu(\alpha)$ be a classical probability mixture of coherent pump states (with the output mode in vacuum), where $\nu$ is a Borel probability measure on $\C^d$ whose intensity random vector $X=(|\alpha_1|^2,\ldots,|\alpha_d|^2)$ satisfies $\E[X_j^{3R+4}]<\infty$ for every $1\le j\le d$. Let $J_\hbar(t) := \operatorname{Tr}\bigl(U(t)\rho_{\mathrm{in}} U(t)^* a_0^\dagger a_0\bigr)$ and let $\E[J_{\cl}(t)] := \int_{\C^d} J_{\cl}(t;\alpha)\,d\nu(\alpha)$ be the classical ensemble average with the \emph{same} initial amplitude distribution $\nu$. Then for fixed $\hbar>0$,
\begin{equation}\label{eq:mixture-deficit}
J_\hbar(t) - \E[J_{\cl}(t)]
=
-\frac{|g|^4}{3}\,\E\bigl[D_{\mathbf{r}}(X;\hbar)\bigr]\,t^4 + O(t^6)
\qquad (t\to 0).
\end{equation}
If $R\ge 2$, $g\neq 0$, and $\nu\bigl(\{\alpha\in\C^d : \alpha_1\cdots\alpha_d\neq 0\}\bigr) > 0$, then $\E[D_{\mathbf{r}}(X;\hbar)]>0$ and $J_\hbar(t) < \E[J_{\cl}(t)]$ for all sufficiently small nonzero $t$.
\end{corollary}

\begin{proof}
By Tonelli's theorem and the bound $0\le J_{\hbar,\mathbf{p}}(t)\le \hbar p_1$, the trace $J_\hbar(t) = \int_{\C^d} J_\hbar(t;\alpha)\,d\nu(\alpha)$ is finite for every $t\in\R$ (bounded by $\E[X_1]<\infty$). From~\eqref{eq:sector-rem} and Step~3 of the proof of Theorem~\ref{thm:quartic-deficit}, the polynomials $Q_{\mathrm{q}}(x;\hbar,|g|)$ and $Q_{\cl}(x;|g|)$ in~\eqref{eq:global-remainder} have total degree in $x$ at most $3R+4$ (specifically $3R+4$ for $Q_{\mathrm{q}}$ and $3R-2$ for $Q_{\cl}$), while $D_{\mathbf{r}}(x;\hbar)$ has degree at most $2R-2$. By H\"older's inequality (or the elementary bound $X^{\boldsymbol{\ell}} \le 1 + \sum_{j=1}^d X_j^{|\boldsymbol{\ell}|}$), the hypothesis $\E[X_j^{3R+4}]<\infty$ ensures that every monomial of total degree at most $3R+4$ in $X$ is $\nu$-integrable. Integrating~\eqref{eq:global-remainder} against $d\nu(\alpha)$ therefore yields
\[
\left|
\bigl(J_\hbar(t) - \E[J_{\cl}(t)]\bigr) + \frac{|g|^4}{3}\,\E\bigl[D_{\mathbf{r}}(X;\hbar)\bigr]\,t^4
\right|
\le
\E\bigl[Q_{\mathrm{q}}(X;\hbar,|g|) + Q_{\cl}(X;|g|)\bigr]\,t^6
\]
for all $t\in\R$, proving~\eqref{eq:mixture-deficit}. Under the stated positivity conditions, $D_{\mathbf{r}}(X;\hbar)>0$ on a set of positive $\nu$-measure and $D_{\mathbf{r}}(X;\hbar)\ge 0$ everywhere, so $\E[D_{\mathbf{r}}(X;\hbar)]>0$.
\end{proof}

As a concrete illustration, consider thermal pump modes~\cite{Glauber1963}, whose Glauber--Sudarshan $P$-representation is a Gaussian mixture of coherent states with independent exponentially distributed intensities $X_j\sim\operatorname{Exp}(1/\bar{x}_j)$ (satisfying $\E[X_j^m]=m!\,\bar{x}_j^m$):
\begin{itemize}
\item For \textbf{SFG} with independent thermal pumps of mean intensities $\bar{x},\bar{y}$, $\E[XY]=\bar{x}\bar{y}$, so the quartic deficit $-\frac{\hbar|g|^4}{3}\bar{x}\bar{y}\,t^4$ is \emph{identical} to that of coherent pumps with the same mean intensities.
\item For \textbf{SHG} with a thermal pump of mean intensity $\bar{x}$, photon bunching gives $\E[X^2]=2\bar{x}^2$, so the quartic deficit doubles to $-\frac{4\hbar|g|^4}{3}\bar{x}^2 t^4$--matching the same factor of $2$ that doubles the leading $t^2$ conversion rate, leaving the fractional deficit $-\frac{2\hbar|g|^2}{3}t^2$ invariant across all classical pump statistics.
\end{itemize}

\subsection*{Short-time universality versus late-time dephasing}

Theorem~\ref{thm:quartic-deficit} and Corollary~\ref{cor:mixtures} are strictly local-in-time statements, not global ordering inequalities over later conversion cycles. At longer times, the quantum and classical dynamics diverge qualitatively: in nondegenerate SFG with $x\neq y$, for instance, the classical trajectory $J_{\cl}(t)$ executes periodic Jacobi-elliptic oscillations that return periodically to $J_{\cl}=0$, whereas the quantum expectation $J_\hbar(t)=\sum_{\mathbf{p}} w_{\mathbf{p}} J_{\hbar,\mathbf{p}}(t)$ averages finite-matrix oscillations across charge sectors with incommensurate eigenfrequencies. Because these sector oscillations dephase (exhibiting collapse and partial revival), $J_\hbar(t)$ settles near a strictly positive plateau and therefore \emph{exceeds} $J_{\cl}(t)$ whenever the classical cycle swings back near zero. The universal deficit is thus a signature of the initial conversion window before multi-sector dephasing sets in.

\section{Structural boundaries of the resonant algebraic model}

The construction developed here keeps three distinct layers cleanly separated:
\begin{enumerate}
\item \textbf{Kinematics:} the polynomial CCR $*$-algebra $\mathcal{A}_\hbar$ and its vacuum GNS representation on Fock space $\mathcal{F}$.
\item \textbf{Dynamics:} a symmetric interaction Hamiltonian $H\in\mathcal{A}_{\hbar,0}$ of grade zero under the Manley--Rowe charge grading, whose finite-dimensional charge sectors guarantee essential self-adjointness.
\item \textbf{Classical approximation:} the Berezin--Wick star-product calculus and its pointwise $\hbar\to 0$ limit, rather than treating Wick symbols as multiplicative homomorphisms.
\end{enumerate}

At the same time, it is important to record what this finite-mode algebraic framework does \emph{not} derive on its own. Spatial mode profiles and nonlinear susceptibilities enter exclusively through the coupling constant $g$--schematically, for a $\chi^{(2)}$ medium,
\[
g \propto \int \chi^{(2)}(r)\,u_1(r) u_2(r)\overline{u_0(r)}\,dr,
\]
rather than through the multiplication table of an abstract mode algebra. Frequency resonance, spatial phase matching, group-velocity dispersion, propagation (eikonal or paraxial equations), and optical losses all require additional physical modeling beyond the Manley--Rowe grading.

What the framework \emph{does} provide is a rigorous, transparent foundation in which finite-dimensional charge sectors make nonlinear bosonic dynamics elementary, the classical coupled-mode equations emerge cleanly as the $\hbar\to 0$ limit of Wick-symbol calculus, and a universal, parameter-free short-time quantum deficit separates every nonlinear frequency-conversion process from its classical counterpart.

\end{document}